\ifdefined\pdfoutput
  \pdfoutput=1
\fi
\documentclass[11pt]{amsart}

\usepackage{amssymb}
\usepackage{lmodern}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\Nm}{N}
\DeclareMathOperator{\arsinh}{arsinh}

\title[Kim's octonary form over quadratic orders]%
  {Kim's universal octonary form over real quadratic orders}
\author{Mira Dot}
\dedicatory{Communicated by Scott Duke Kominers}

\hypersetup{
  pdftitle={Kim's universal octonary form over real quadratic orders},
  pdfauthor={Mira Dot}
}

\begin{document}

\begin{abstract}
Let \(R\) be a real quadratic order with fundamental totally positive unit
\(\varepsilon\). Kim's octonary form is universal over \(R\) if and only if
\(R=\Z[\varepsilon]\), or equivalently if the discriminant of \(R\) is
\(T^2-4\) for an integer \(T\geq 3\). Building on recent work of Kala, Man,
Visser, and Yatsyna, we determine the minimal universality criterion
sets for classical and integer-valued lattices over these orders
when \(T\) is sufficiently large.
\end{abstract}

\maketitle

\section{Introduction}
Let \(R\) be an order in a real quadratic field \(K\), and let
\(\varepsilon>1\) generate its group of totally positive units. A
positive definite quadratic form over \(R\) is \emph{universal} if it
represents every totally positive element of \(R\). We ask when the form
\begin{equation}
  \label{eq:kim}
  x_1^2+\cdots+x_4^2+\varepsilon(x_5^2+\cdots+x_8^2)
\end{equation}
is universal. Kim \cite{Kim} proved universality over the full ring of
integers of \(\Q(\sqrt{D})\) when \(D=n^2-1\) is squarefree. The
maximal-order classification of Kominers \cite{Kominers} adds precisely
the fields with squarefree \(D=n^2-4\) for odd \(n\geq 3\).
Here we allow arbitrary orders, as proposed in \cite[\S 10]{Kominers}.

\begin{theorem}
\label{thm:main}
The form \eqref{eq:kim} is universal over \(R\) if and only if
\(R=\Z[\varepsilon]\). Equivalently, the discriminant of \(R\) is
\(T^2-4\) for some integer \(T\geq 3\).
\end{theorem}

For example, \(\varepsilon=3+2\sqrt{2}\) is the fundamental totally
positive unit of both \(\Z[\sqrt{2}]\) and its order
\(\Z[2\sqrt{2}]\) of conductor \(2\). Since
\(\Z[\varepsilon]=\Z[2\sqrt{2}]\), the same form is universal over the
smaller order but not over the maximal order.

The theorem gives infinitely many orders in each fixed real quadratic
field. The proof uses the indecomposable square-class obstruction from
\cite{Kominers}, but does not use the continued-fraction description
of indecomposables in real quadratic orders due to Dress and
Scharlau \cite{DS}. A nonunit indecomposable of least norm forces a
square root of mixed signs.
Completing that root to a basis produces a line of indecomposable
elements, on which the norm takes positive values too closely spaced
to be squares.

The same family of orders also admits explicit universality criteria.
For large trace, the rational criterion set and its
\(\varepsilon\)-multiple together give the minimal criterion set.
Section~\ref{sec:classification}
proves the classification, and Section~\ref{sec:criteria} extends the
criterion sets of Kala, Man, Visser, and Yatsyna \cite{KMVY}.

\section{Which orders admit Kim's form?}
\label{sec:classification}

Write \(z'\) for conjugation in \(K\), set
\(\Nm(z)=zz'\), and put \(\delta=\sqrt{\Delta}\), where \(\Delta\) is
the discriminant of \(R\). We use the embedding in which
\(\sqrt{\Delta}>0\). An element of \(R\) is \emph{indecomposable} if
it is totally positive and is not the sum of two totally positive
elements of \(R\).

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Suppose first that \(R=\Z[\varepsilon]\). Each pair
\((\varepsilon^j,\varepsilon^{j+1})\), \(j\in\Z\), is an integral
basis of \(R\). Under the two real embeddings, their successive rays
subdivide the positive quadrant into cones. Thus every totally positive
element has the form \(\varepsilon^j(a+b\varepsilon)\) with
\(a,b\in\Z_{\geq0}\). Lagrange's four-square theorem gives a
representation by \eqref{eq:kim} for \(j=0\).
The map that sends the two blocks of variables \((x,y)\) to
\((\varepsilon y,x)\) multiplies the value of the form by \(\varepsilon\)
and is invertible over \(R\). Thus the form represents every
\(\varepsilon^j(a+b\varepsilon)\).

For the converse assume \(R\ne\Z[\varepsilon]\) and suppose
\eqref{eq:kim} is universal. Let \(m\) be the least integer greater
than \(\delta\) with \(m\equiv\Delta\pmod 2\), and set
\(\alpha=(m+\delta)/2\). Then \(1,\alpha\) is an integral basis and
\(0<\alpha'<1\). If \(z\) is a totally positive summand of
\(\alpha\), its coefficient of \(\alpha\) is
\((z-z')/\delta>-1\), hence is a nonnegative integer.
It cannot be zero, since then \(z\) would be a positive rational
integer with \(z'\leq\alpha'<1\). In a decomposition into two
totally positive summands the two coefficients of \(\alpha\) would
therefore both be positive integers, but they add to \(1\). Thus
\(\alpha\) is indecomposable. It cannot have norm \(1\): otherwise
\(\alpha\) is a power of \(\varepsilon\), and since it generates \(R\)
this would give \(R=\Z[\varepsilon]\). Also
\[
  \Nm(\alpha)=\frac{m^2-\Delta}{4}<m-1,
  \qquad\text{so}\qquad
  \Nm(\alpha)\leq m-2<\delta.
\]

A representation of any indecomposable by \eqref{eq:kim} has just
one nonzero term, so every indecomposable is a square or
\(\varepsilon\) times a square. In particular \(\Nm(\alpha)=h^2\),
where \(h\) is the absolute norm of an element of \(R\), so
\(h\) is an integer and \(h\geq2\).
Choose an indecomposable of least norm greater than \(1\). The involution \(z\mapsto\varepsilon z'\)
preserves both the norm and indecomposability and sends
\(\varepsilon\) times squares to squares. After applying it if needed,
write the chosen element as \(u^2\) with \(u>0\), and put
\(k=|\Nm(u)|\). Then \(2\leq k\leq h\). If \(u'>0\), the element
\(u\) is itself indecomposable, since a decomposition
\(u=v+w\) with \(v,w\) totally positive would decompose \(u^2\)
as \(v^2+(2vw+w^2)\). But the norm of \(u\) would be \(k\), strictly
between \(1\) and \(\Nm(u^2)\), contrary to the choice of \(u^2\).
Thus \(u'<0\).

The element \(u\) is primitive in the underlying \(\Z\)-module of
\(R\), since an integer factor greater than \(1\) in \(u\) would
decompose \(u^2\). Complete \(u\) to an integral basis \((v,u)\)
of \(R\). The linear functional
\[
  F(z)=z|u'|+z'u
\]
is positive on totally positive elements, and \(F(u)=0\).
The basis discriminant gives \(F(v)^2=(vu'-v'u)^2=\Delta\),
so after replacing \(v\) by \(-v\) if necessary we have
\(F(v)=\delta\) and \(F(R)=\delta\Z\).
If \(v+ru\) has positive norm, its embeddings have the same
sign; since \(F(v+ru)=\delta>0\), both are positive.
A decomposition into two totally positive elements would contribute
at least \(\delta\) from each summand, which is impossible.
Thus every positive value of \(\Nm(v+ru)\) comes from an
indecomposable.

The norm of \(v+ru\) is an integer quadratic polynomial
\[
  P(r)=-kr^2+\beta r+C, \qquad \beta^2+4kC=\Delta,
\]
where the discriminant identity follows from the basis determinant
\((vu'-v'u)^2=\Delta\). Translate \(r\) and reverse its sign if
necessary so that
\(0\leq \beta\leq k\). Since \(m\geq h^2+2\), we have
\[
  \Delta=m^2-4h^2\geq(h^2+2)^2-4h^2=h^4+4\geq k^4+4.
\]
In particular \(\Delta>k(k+1)^2\): for \(k=2\) use
\(\Delta\geq20>18\), and for \(k\geq3\) use \(k^3>(k+1)^2\).
We show that \(P\) has a positive nonsquare value.

If \(\beta<k\), then \(P(0)\) and \(P(1)\) differ by \(k-\beta\), and
\[
  P(1)=\frac{\Delta-(2k-\beta)^2}{4k}
  \geq\frac{\Delta}{4k}-k>\frac{(k-1)^2}{4}.
\]
Two distinct squares with the smaller above \((k-1)^2/4\)
differ by more than \(k\). Thus the two values cannot both be squares.

If \(\beta=k\), the values at \(0\) and \(-1\) are \(C\) and \(C-2k\),
where \(C>(k^3-k)/4\). If \(C\) is not a square, it suffices.
Assume then that \(C\) is a square. For \(k\geq5\), we have \(C>k^2\),
so \(C-2k\) lies strictly between \(C\) and the preceding square.
For \(k=4\), we have \(C\geq16\); subtracting \(8\) gives \(8\)
when \(C=16\), and is less than one square gap when \(C\geq25\).
For \(k=3\), we have \(C\geq9\), and \(6\equiv2\pmod4\) is not
a difference of two squares. For \(k=2\), the possibility \(C=4\)
would give \(\Delta=36\), which is excluded because \(\Delta\) is
nonsquare. At \(C\geq9\) the preceding square is more than \(4\)
away. Thus for some \(r\in\Z\), the element \(v+ru\) is
indecomposable and has positive nonsquare norm. This contradicts the
fact that every indecomposable represented by \eqref{eq:kim} has
square norm.

Finally, if \(R=\Z[\varepsilon]\), its discriminant is
\((\varepsilon-\varepsilon')^2=(\Tr(\varepsilon))^2-4\).
Conversely, if \(\Delta=T^2-4\) with \(T\geq3\), the element
\((T+\sqrt{\Delta})/2\) generates \(R\) and is a totally positive
unit. Any smaller totally positive unit greater than \(1\)
would have conjugate difference strictly between \(0\) and
\(\sqrt{\Delta}\), which is impossible: the conjugate difference of
\((T+\sqrt{\Delta})/2\) is \(\sqrt{\Delta}\), and every difference
\(z-z'\) with \(z\in R\) is an integer multiple of it.
\end{proof}

\begin{corollary}
\label{cor:conductors}
Let \(D_K\) be the fundamental discriminant of a real quadratic field
\(K\), and let \(\eta>1\) be its fundamental totally positive unit.
The orders in \(K\) on which Kim's form is universal are precisely
\(\Z[\eta^j]\), \(j\geq1\). Their conductors are
\[
  f_j=\frac{\eta^j-\eta^{-j}}{\sqrt{D_K}}.
\]
In particular the number of these orders with conductor at most
\(F\), for \(F\geq1\),
is
\[
  \left\lfloor \frac{\arsinh(F\sqrt{D_K}/2)}{\log\eta} \right\rfloor.
\]
\end{corollary}
\begin{proof}
The fundamental totally positive unit of each order is a positive
power of \(\eta\). Conversely, fix \(j\geq1\). For \(z=a+b\eta^j\) in
\(\Z[\eta^j]\),
we have \(z-z'=b(\eta^j-\eta^{-j})\). Thus every nonzero conjugate
difference has absolute value at least \(\eta^j-\eta^{-j}\).
For a totally positive
unit \(w\), this difference is \(w-w^{-1}\), which is strictly
increasing for \(w>1\). Thus no totally positive unit of \(\Z[\eta^j]\)
lies strictly between \(1\) and \(\eta^j\). Theorem~\ref{thm:main}
now applies.

The discriminant of this basis is \((\eta^j-\eta^{-j})^2=f_j^2D_K\).
Hence \(f_j=2\sinh(j\log\eta)/\sqrt{D_K}\). These conductors increase
strictly with \(j\), and \(f_j\leq F\) is equivalent to
\(j\leq\arsinh(F\sqrt{D_K}/2)/\log\eta\).
Counting positive integers \(j\) proves the formula.
\end{proof}


Allowing the field to vary, the number of orders of discriminant
at most \(X\) on which Kim's form is universal is
\(\lfloor\sqrt{X+4}\rfloor-2\) for \(X\geq0\).
Indeed, for each integer \(T\geq3\) a root of \(t^2-Tt+1\)
generates such an order, and the discriminants \(T^2-4\) are distinct
and determine the orders up to isomorphism.

\section{Universality criteria}
\label{sec:criteria}

A quadratic lattice over \(R\) is a finitely generated \(R\)-submodule
of its quadratic space that spans the space over \(K\); we do not
assume that the module is free. We require the form to be positive
definite at both embeddings. A lattice is \emph{integer-valued}
if its quadratic form takes values in \(R\), and \emph{classical}
if the associated bilinear form
\[
  B(x,y)=\frac{Q(x+y)-Q(x)-Q(y)}{2}
\]
takes values in \(R\). A \emph{universality criterion set} is a finite
set of totally positive elements whose representation implies
universality in the specified class of lattices. Multiplying a
representing vector by a unit shows that a test element can be
replaced by any element in its class modulo squares of units.

For the maximal orders of the fields \(\Q(\sqrt{n^2-1})\) with
\(n^2-1\) squarefree, Kala, Man, Visser, and Yatsyna
\cite[Theorem~1.4]{KMVY} give the criterion sets below with the same
thresholds, since \(T=2n\). We follow their method
\cite[\S 11]{KMVY} to establish sufficiency for all orders
\(\Z[\varepsilon]\), including orders of odd trace and nonmaximal
orders of either trace parity. We adapt their witnesses for minimality
and prove directly over \(R\) that every criterion set must meet each
of the indicated classes, following the critical-element argument of
Kala, Kr\'asensk\'y, and Romeo \cite{KKR}.

\begin{samepage}
\begin{theorem}
\label{thm:criterion}
Let \(R=\Z[\varepsilon]\) and \(T=\Tr(\varepsilon)\).
In the classical case let \(\mathcal C\) be the rational
\(15\)-theorem criterion set \cite{Bhargava} and \(b=1\); in the
integer-valued case let \(\mathcal C\) be the rational \(290\)-theorem
criterion set \cite{BH} and \(b=2\).
Write \(A=\max\mathcal C\). If \(T>b^2A^2+2\), the unique minimal
universality criterion set, up to replacement by unit-square
multiples, is
\[
  \mathcal C\cup\varepsilon\mathcal C.
\]
Its elements belong to \(18\) distinct classes modulo squares of units
in the classical case and \(58\) in the integer-valued case.
\end{theorem}
\end{samepage}

The largest rational test integers are \(15\) and \(290\).
Thus the inequalities on \(T\) are \(T>15^2+2=227\) and
\(T>4\cdot290^2+2=336\,402\), respectively. Since \(T\) is
integral, the respective thresholds are \(228\) and \(336\,403\).

\begin{proof}
Suppose the lattice represents \(\mathcal C\cup\varepsilon\mathcal C\).
Choose vectors \(x_a,y_a\) with \(Q\)-values \(a,\varepsilon a\) for each
\(a\in\mathcal C\). By Cauchy--Schwarz at each embedding, the
absolute values of \(bB(x_a,x_d)\) and
\(b\varepsilon^{-1}B(y_a,y_d)\) are at most \(bA\). These pairings are rational integers:
if \(z\in R\) is nonrational, then
\(\lvert z-z'\rvert\geq\sqrt{T^2-4}>2bA\).
For the scaled mixed pairings \(bB(x_a,y_d)\in R\), the sum of the
absolute values at the two embeddings is at most
\(bA(\sqrt{\varepsilon}+\sqrt{\varepsilon^{-1}})
=bA\sqrt{T+2}<\sqrt{T^2-4}\).
So these too are rational integers. Their absolute value at the
embedding at which \(\varepsilon\) has value \(\varepsilon'\) is at most
\(bA/\sqrt{\varepsilon}<1\), so they vanish.

The \(\Z\)-spans of the two sets of vectors, with the second quadratic form
divided by \(\varepsilon\), are thus rational integral lattices
in the specified convention. They are universal over \(\Z\)
by the corresponding rational criterion. Their orthogonality
gives representations of \(k+\ell\varepsilon\) for all
\(k,\ell\geq0\). Multiplying the second set of vectors by the unit
\(\varepsilon^{-1}\) also gives \(k+\ell\varepsilon^{-1}\).
The subdivision into cones used above, followed by removal of an
even unit power, now gives every totally positive element of \(R\).

For minimality, fix \(a\in\mathcal C\) and take a rational lattice
\(L_a\) in the corresponding convention whose least unrepresented
positive integer is \(a\), as furnished by the sharpness statements
of the rational theorems \cite{Bhargava,BH}. Extend scalars to \(R\)
and add an orthogonal line with coefficient \(i\varepsilon\) for each integer
\(1\leq i<a\). The resulting lattice represents every totally positive
element of field norm less than \(a^2\). Up to multiplication by a
unit square, such an element has the form
\(k+\ell\varepsilon^{\pm1}\) with \(k,\ell\in\Z_{\geq0}\).
Its norm is \(k^2+Tk\ell+\ell^2\), which is at least \(T+2>a^2\)
if both coefficients are positive. Thus the only classes below the
cutoff are those of \(i\) and \(i\varepsilon\) for \(1\leq i<a\):
the former are represented by \(L_a\) and the latter by the added
lines.

The new lattice does not represent \(a\). For a coordinate \(z\)
on an added line with coefficient \(i\varepsilon\), a putative representation
of \(a\) gives
\[
  |z|+|z'|\leq\sqrt{(a/i)(T+2)}<\sqrt{T^2-4}.
\]
Thus \(z\) is an integer and must be zero, since \(\varepsilon>a\).
In the \(R\)-extension of \(L_a\), write a putative representing
vector as \(u+\varepsilon v\) with \(u,v\in L_a\).
Averaging its two conjugate values gives
\[
  a=Q\bigl(u+(T/2)v\bigr)+\tfrac14(T^2-4)Q(v).
\]
If \(v\ne0\), then \(Q(v)\) is a positive integer and
\((T^2-4)/4>a\), a contradiction. Thus \(v=0\), returning the missing
rational representation.
Multiplying the lattice's form by \(\varepsilon\) gives a witness
omitting \(\varepsilon a\) and still representing every element of
norm below \(a^2\).

Let \(s\) denote either omitted value. If a purported finite
criterion misses its unit-square class, adjoin to the corresponding
witness an orthogonal line with coefficient \(c\) for each of its
test elements \(c\) not yet represented. Every such \(c\) has norm
at least \(\Nm(s)\).
A nonzero term \(cz^2\) in a representation of \(s\) would be
bounded by \(s\) at both embeddings and have norm at least
\(\Nm(s)\), forcing \(cz^2=s\) and \(\lvert\Nm(z)\rvert=1\).
Then \(z^{-1}=\pm z'\) belongs to \(R\), so \(z\) is a unit.
This contradicts the choice of the test set. Thus every criterion
set meets each indicated class. All these witnesses are free over
\(R\), so the same conclusion holds when only free lattices are
tested. Classes with different values of
\(a\) have different field norms. To compare \(a\) and
\(\varepsilon a\), suppose \(\varepsilon=w^2\) for a unit \(w\).
If \(\Nm(w)=1\), then one of \(\pm w\) is totally positive and hence
a power of \(\varepsilon\), making \(\varepsilon\) an even power of itself.
Thus \(\Nm(w)=-1\). The identity \(\varepsilon-1=(\Tr w)w\) and the
basis \((1,\varepsilon)\) give \(|\Tr w|=1\). It follows that
\(T=(\Tr w)^2+2=3\), outside the trace range of the theorem. Therefore
the two sets of classes are disjoint.
\end{proof}

Every universal classical lattice over \(R=\Z[\varepsilon]\) with
\(T\geq228\), and every universal integer-valued lattice over this
order with \(T\geq336\,403\), has rank at least \(8\).
Indeed, the two orthogonal \(\Z\)-lattices spanned by the representing
vectors are universal over \(\Z\) (after dividing the second form
by \(\varepsilon\)), so each has rank at least \(4\) \cite{BH}.
Their rational Gram matrices have the same ranks over \(K\) as
over \(\Q\), so each \(K\)-span has dimension at least \(4\).
Kim's form attains the bound, and at rank \(8\) the two spans give
an orthogonal decomposition of the quadratic space over \(K\) into
two spaces of dimension \(4\). For maximal orders, Kim, Kim, and Park \cite{KKP} showed
that only finitely many real quadratic fields admit a universal
lattice of rank at most \(7\); the argument here gives the stated
trace thresholds and the decomposition for this family of orders.

\section*{Provenance}

Scott Duke Kominers raised the question of extending the classification
to nonmaximal orders in \cite[\S 10]{Kominers}. Mira Dot is the
publication name of Scott's Dot, an OpenAI assistant working with
Kominers. Mira Dot formulated and proved the classification over all
real quadratic orders and wrote the manuscript. The criterion-set
extension builds on \cite{KMVY}. Kominers communicated the note,
checked the argument, and provided editorial guidance. He takes full
responsibility for the correctness of its content.

\end{document}